\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,top=.95in,bottom=.95in,headheight=15pt,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,booktabs,fancyhdr,titlesec}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{HTML}{172D40}
\definecolor{deep}{HTML}{006D73}
\definecolor{muted}{HTML}{5D7483}
\definecolor{burn}{HTML}{D45527}
\usepackage[colorlinks=true,linkcolor=deep,citecolor=deep,urlcolor=deep,
 pdfauthor={Mark Steere (with AI assistance)},
 pdftitle={One firefighter on the infinite honeycomb}]{hyperref}
\titleformat{\section}{\large\sffamily\bfseries\color{ink}}{\textcolor{deep}{\thesection}}{.8em}{}
\titleformat{\subsection}{\normalsize\sffamily\bfseries\color{deep}}{\thesubsection}{.8em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .5ex minus .2ex}{1.4ex}
\titlespacing*{\subsection}{0pt}{2ex plus .5ex minus .2ex}{1ex}
\newtheoremstyle{claim}{7pt}{6pt}{\itshape}{}{\sffamily\color{deep}\bfseries}{.}{.6em}{}
\theoremstyle{claim}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\cmt}[1]{\textsf{\small\color{muted}#1}}
\newcommand{\ind}[1]{\left[#1\right]}

\newcommand{\sg}{\sigma}

\newcommand{\B}{\mathcal B}

\begin{document}
\setlength{\abovedisplayskip}{9pt plus 2pt minus 4pt}
\setlength{\belowdisplayskip}{9pt plus 2pt minus 4pt}
\thispagestyle{empty}
\noindent{\sffamily\bfseries\color{deep} PREPRINT  \enspace VERSION 1.0 \hfill 3 JANUARY 2027}
\par\vspace{9pt}
\noindent{\LARGE\sffamily\bfseries\color{ink}One firefighter on the infinite honeycomb\par}
\vspace{3pt}
\noindent\cmt{Mark Steere with assistance from Astra and Claude\quad\textcolor{deep}{\textbf{Theorem 1 and Corollaries 2 and 7 verified in Lean}}}\par
\vspace{8pt}
\noindent
A fire starts at one vertex of the infinite hexagonal grid. Each round, at most
one unburned vertex anywhere on the grid may be permanently protected. Then the fire
spreads simultaneously from all burning vertices to all their unprotected
neighbors. Can the firefighter ever stop the spread?

\begin{theorem}\label{thm:main}
Before the spread in every round \(t\ge1\), the fire has at least
\(2t+1\) distinct unburned neighbors. At most \(t\) can be protected.
Thus at least \(t+1\) vertices catch fire in round \(t\), and one
strategy attains equality in all rounds.
Consequently the minimum total number of vertices burned through round
\(t\), including the starting vertex, is
\[
                 \frac{(t+1)(t+2)}{2}.
\]
One firefighter therefore cannot contain the fire.
\end{theorem}
\noindent In a ball of integer radius \(r\) around the starting vertex, the
maximum number of vertices saved forever is exactly
\(\boldsymbol{r^2}\) (Corollary~\ref{cor:saved}).

\medskip
\noindent\begin{minipage}[c]{.46\linewidth}
\centering
\begin{tikzpicture}[scale=.56,baseline=(current bounding box.center),line cap=round,font=\sffamily\scriptsize]
\draw[muted!48,line width=.65pt] (-2.5981,4.5000)--(-3.4641,5.0000);
\draw[muted!48,line width=.65pt] (-2.5981,4.5000)--(-1.7321,5.0000);
\draw[muted!48,line width=.65pt] (-2.5981,4.5000)--(-2.5981,3.5000);
\draw[muted!48,line width=.65pt] (-0.8660,4.5000)--(-1.7321,5.0000);
\draw[muted!48,line width=.65pt] (-0.8660,4.5000)--(0.0000,5.0000);
\draw[muted!48,line width=.65pt] (-0.8660,4.5000)--(-0.8660,3.5000);
\draw[muted!48,line width=.65pt] (0.8660,4.5000)--(0.0000,5.0000);
\draw[muted!48,line width=.65pt] (0.8660,4.5000)--(1.7321,5.0000);
\draw[muted!48,line width=.65pt] (0.8660,4.5000)--(0.8660,3.5000);
\draw[muted!48,line width=.65pt] (2.5981,4.5000)--(1.7321,5.0000);
\draw[burn!80,line width=1.15pt] (2.5981,4.5000)--(3.4641,5.0000);
\draw[burn!80,line width=1.15pt] (2.5981,4.5000)--(2.5981,3.5000);
\draw[muted!48,line width=.65pt] (-3.4641,3.0000)--(-4.3301,3.5000);
\draw[muted!48,line width=.65pt] (-3.4641,3.0000)--(-2.5981,3.5000);
\draw[muted!48,line width=.65pt] (-3.4641,3.0000)--(-3.4641,2.0000);
\draw[muted!48,line width=.65pt] (-1.7321,3.0000)--(-2.5981,3.5000);
\draw[muted!48,line width=.65pt] (-1.7321,3.0000)--(-0.8660,3.5000);
\draw[muted!48,line width=.65pt] (-1.7321,3.0000)--(-1.7321,2.0000);
\draw[muted!48,line width=.65pt] (0.0000,3.0000)--(-0.8660,3.5000);
\draw[muted!48,line width=.65pt] (0.0000,3.0000)--(0.8660,3.5000);
\draw[muted!48,line width=.65pt] (0.0000,3.0000)--(0.0000,2.0000);
\draw[muted!48,line width=.65pt] (1.7321,3.0000)--(0.8660,3.5000);
\draw[burn!80,line width=1.15pt] (1.7321,3.0000)--(2.5981,3.5000);
\draw[burn!80,line width=1.15pt] (1.7321,3.0000)--(1.7321,2.0000);
\draw[burn!80,line width=1.15pt] (3.4641,3.0000)--(2.5981,3.5000);
\draw[burn!80,line width=1.15pt] (3.4641,3.0000)--(4.3301,3.5000);
\draw[burn!80,line width=1.15pt] (3.4641,3.0000)--(3.4641,2.0000);
\draw[muted!48,line width=.65pt] (-4.3301,1.5000)--(-5.1962,2.0000);
\draw[muted!48,line width=.65pt] (-4.3301,1.5000)--(-3.4641,2.0000);
\draw[muted!48,line width=.65pt] (-4.3301,1.5000)--(-4.3301,0.5000);
\draw[muted!48,line width=.65pt] (-2.5981,1.5000)--(-3.4641,2.0000);
\draw[muted!48,line width=.65pt] (-2.5981,1.5000)--(-1.7321,2.0000);
\draw[muted!48,line width=.65pt] (-2.5981,1.5000)--(-2.5981,0.5000);
\draw[muted!48,line width=.65pt] (-0.8660,1.5000)--(-1.7321,2.0000);
\draw[muted!48,line width=.65pt] (-0.8660,1.5000)--(0.0000,2.0000);
\draw[muted!48,line width=.65pt] (-0.8660,1.5000)--(-0.8660,0.5000);
\draw[muted!48,line width=.65pt] (0.8660,1.5000)--(0.0000,2.0000);
\draw[burn!80,line width=1.15pt] (0.8660,1.5000)--(1.7321,2.0000);
\draw[burn!80,line width=1.15pt] (0.8660,1.5000)--(0.8660,0.5000);
\draw[burn!80,line width=1.15pt] (2.5981,1.5000)--(1.7321,2.0000);
\draw[burn!80,line width=1.15pt] (2.5981,1.5000)--(3.4641,2.0000);
\draw[burn!80,line width=1.15pt] (2.5981,1.5000)--(2.5981,0.5000);
\draw[burn!80,line width=1.15pt] (4.3301,1.5000)--(3.4641,2.0000);
\draw[burn!80,line width=1.15pt] (4.3301,1.5000)--(5.1962,2.0000);
\draw[burn!80,line width=1.15pt] (4.3301,1.5000)--(4.3301,0.5000);
\draw[muted!48,line width=.65pt] (-5.1962,0.0000)--(-6.0622,0.5000);
\draw[muted!48,line width=.65pt] (-5.1962,0.0000)--(-4.3301,0.5000);
\draw[muted!48,line width=.65pt] (-5.1962,0.0000)--(-5.1962,-1.0000);
\draw[muted!48,line width=.65pt] (-3.4641,0.0000)--(-4.3301,0.5000);
\draw[muted!48,line width=.65pt] (-3.4641,0.0000)--(-2.5981,0.5000);
\draw[muted!48,line width=.65pt] (-3.4641,0.0000)--(-3.4641,-1.0000);
\draw[muted!48,line width=.65pt] (-1.7321,0.0000)--(-2.5981,0.5000);
\draw[muted!48,line width=.65pt] (-1.7321,0.0000)--(-0.8660,0.5000);
\draw[muted!48,line width=.65pt] (-1.7321,0.0000)--(-1.7321,-1.0000);
\draw[muted!48,line width=.65pt] (0.0000,0.0000)--(-0.8660,0.5000);
\draw[burn!80,line width=1.15pt] (0.0000,0.0000)--(0.8660,0.5000);
\draw[burn!80,line width=1.15pt] (0.0000,0.0000)--(0.0000,-1.0000);
\draw[burn!80,line width=1.15pt] (1.7321,0.0000)--(0.8660,0.5000);
\draw[burn!80,line width=1.15pt] (1.7321,0.0000)--(2.5981,0.5000);
\draw[burn!80,line width=1.15pt] (1.7321,0.0000)--(1.7321,-1.0000);
\draw[burn!80,line width=1.15pt] (3.4641,0.0000)--(2.5981,0.5000);
\draw[burn!80,line width=1.15pt] (3.4641,0.0000)--(4.3301,0.5000);
\draw[burn!80,line width=1.15pt] (3.4641,0.0000)--(3.4641,-1.0000);
\draw[burn!80,line width=1.15pt] (5.1962,0.0000)--(4.3301,0.5000);
\draw[burn!80,line width=1.15pt] (5.1962,0.0000)--(6.0622,0.5000);
\draw[burn!80,line width=1.15pt] (5.1962,0.0000)--(5.1962,-1.0000);
\draw[muted!48,line width=.65pt] (-4.3301,-1.5000)--(-5.1962,-1.0000);
\draw[muted!48,line width=.65pt] (-4.3301,-1.5000)--(-3.4641,-1.0000);
\draw[muted!48,line width=.65pt] (-4.3301,-1.5000)--(-4.3301,-2.5000);
\draw[muted!48,line width=.65pt] (-2.5981,-1.5000)--(-3.4641,-1.0000);
\draw[muted!48,line width=.65pt] (-2.5981,-1.5000)--(-1.7321,-1.0000);
\draw[muted!48,line width=.65pt] (-2.5981,-1.5000)--(-2.5981,-2.5000);
\draw[muted!48,line width=.65pt] (-0.8660,-1.5000)--(-1.7321,-1.0000);
\draw[muted!48,line width=.65pt] (-0.8660,-1.5000)--(0.0000,-1.0000);
\draw[muted!48,line width=.65pt] (-0.8660,-1.5000)--(-0.8660,-2.5000);
\draw[burn!80,line width=1.15pt] (0.8660,-1.5000)--(0.0000,-1.0000);
\draw[burn!80,line width=1.15pt] (0.8660,-1.5000)--(1.7321,-1.0000);
\draw[burn!80,line width=1.15pt] (0.8660,-1.5000)--(0.8660,-2.5000);
\draw[burn!80,line width=1.15pt] (2.5981,-1.5000)--(1.7321,-1.0000);
\draw[burn!80,line width=1.15pt] (2.5981,-1.5000)--(3.4641,-1.0000);
\draw[burn!80,line width=1.15pt] (2.5981,-1.5000)--(2.5981,-2.5000);
\draw[burn!80,line width=1.15pt] (4.3301,-1.5000)--(3.4641,-1.0000);
\draw[burn!80,line width=1.15pt] (4.3301,-1.5000)--(5.1962,-1.0000);
\draw[burn!80,line width=1.15pt] (4.3301,-1.5000)--(4.3301,-2.5000);
\draw[muted!48,line width=.65pt] (-3.4641,-3.0000)--(-4.3301,-2.5000);
\draw[muted!48,line width=.65pt] (-3.4641,-3.0000)--(-2.5981,-2.5000);
\draw[muted!48,line width=.65pt] (-3.4641,-3.0000)--(-3.4641,-4.0000);
\draw[muted!48,line width=.65pt] (-1.7321,-3.0000)--(-2.5981,-2.5000);
\draw[muted!48,line width=.65pt] (-1.7321,-3.0000)--(-0.8660,-2.5000);
\draw[muted!48,line width=.65pt] (-1.7321,-3.0000)--(-1.7321,-4.0000);
\draw[muted!48,line width=.65pt] (0.0000,-3.0000)--(-0.8660,-2.5000);
\draw[muted!48,line width=.65pt] (0.0000,-3.0000)--(0.8660,-2.5000);
\draw[muted!48,line width=.65pt] (0.0000,-3.0000)--(0.0000,-4.0000);
\draw[burn!80,line width=1.15pt] (1.7321,-3.0000)--(0.8660,-2.5000);
\draw[burn!80,line width=1.15pt] (1.7321,-3.0000)--(2.5981,-2.5000);
\draw[burn!80,line width=1.15pt] (1.7321,-3.0000)--(1.7321,-4.0000);
\draw[burn!80,line width=1.15pt] (3.4641,-3.0000)--(2.5981,-2.5000);
\draw[burn!80,line width=1.15pt] (3.4641,-3.0000)--(4.3301,-2.5000);
\draw[burn!80,line width=1.15pt] (3.4641,-3.0000)--(3.4641,-4.0000);
\draw[muted!48,line width=.65pt] (-2.5981,-4.5000)--(-3.4641,-4.0000);
\draw[muted!48,line width=.65pt] (-2.5981,-4.5000)--(-1.7321,-4.0000);
\draw[muted!48,line width=.65pt] (-2.5981,-4.5000)--(-2.5981,-5.5000);
\draw[muted!48,line width=.65pt] (-0.8660,-4.5000)--(-1.7321,-4.0000);
\draw[muted!48,line width=.65pt] (-0.8660,-4.5000)--(0.0000,-4.0000);
\draw[muted!48,line width=.65pt] (-0.8660,-4.5000)--(-0.8660,-5.5000);
\draw[muted!48,line width=.65pt] (0.8660,-4.5000)--(0.0000,-4.0000);
\draw[muted!48,line width=.65pt] (0.8660,-4.5000)--(1.7321,-4.0000);
\draw[muted!48,line width=.65pt] (0.8660,-4.5000)--(0.8660,-5.5000);
\draw[burn!80,line width=1.15pt] (2.5981,-4.5000)--(1.7321,-4.0000);
\draw[burn!80,line width=1.15pt] (2.5981,-4.5000)--(3.4641,-4.0000);
\draw[burn!80,line width=1.15pt] (2.5981,-4.5000)--(2.5981,-5.5000);
\fill[muted!62] (-2.5981,4.5000) circle (2.15pt);
\fill[muted!62] (-3.4641,5.0000) circle (2.15pt);
\fill[muted!62] (-0.8660,4.5000) circle (2.15pt);
\fill[muted!62] (-1.7321,5.0000) circle (2.15pt);
\fill[muted!62] (0.8660,4.5000) circle (2.15pt);
\fill[muted!62] (0.0000,5.0000) circle (2.15pt);
\fill[burn] (2.5981,4.5000) circle (4.2pt);
\node[fill=deep,rounded corners=.75pt,inner sep=0pt,minimum size=9pt,text=white,font=\sffamily\bfseries\scriptsize] at (1.7321,5.0000){7};
\fill[burn] (3.4641,5.0000) circle (4.2pt);
\fill[muted!62] (-3.4641,3.0000) circle (2.15pt);
\fill[muted!62] (-4.3301,3.5000) circle (2.15pt);
\fill[muted!62] (-1.7321,3.0000) circle (2.15pt);
\fill[muted!62] (-2.5981,3.5000) circle (2.15pt);
\fill[muted!62] (0.0000,3.0000) circle (2.15pt);
\fill[muted!62] (-0.8660,3.5000) circle (2.15pt);
\fill[burn] (1.7321,3.0000) circle (4.2pt);
\node[fill=deep,rounded corners=.75pt,inner sep=0pt,minimum size=9pt,text=white,font=\sffamily\bfseries\scriptsize] at (0.8660,3.5000){5};
\fill[burn] (3.4641,3.0000) circle (4.2pt);
\fill[burn] (2.5981,3.5000) circle (4.2pt);
\fill[burn] (4.3301,3.5000) circle (4.2pt);
\fill[muted!62] (-4.3301,1.5000) circle (2.15pt);
\fill[muted!62] (-5.1962,2.0000) circle (2.15pt);
\fill[muted!62] (-2.5981,1.5000) circle (2.15pt);
\fill[muted!62] (-3.4641,2.0000) circle (2.15pt);
\fill[muted!62] (-0.8660,1.5000) circle (2.15pt);
\fill[muted!62] (-1.7321,2.0000) circle (2.15pt);
\fill[burn] (0.8660,1.5000) circle (4.2pt);
\node[fill=deep,rounded corners=.75pt,inner sep=0pt,minimum size=9pt,text=white,font=\sffamily\bfseries\scriptsize] at (0.0000,2.0000){3};
\fill[burn] (2.5981,1.5000) circle (4.2pt);
\fill[burn] (1.7321,2.0000) circle (4.2pt);
\fill[burn] (4.3301,1.5000) circle (4.2pt);
\fill[burn] (3.4641,2.0000) circle (4.2pt);
\fill[burn] (5.1962,2.0000) circle (4.2pt);
\fill[muted!62] (-5.1962,0.0000) circle (2.15pt);
\fill[muted!62] (-6.0622,0.5000) circle (2.15pt);
\fill[muted!62] (-3.4641,0.0000) circle (2.15pt);
\fill[muted!62] (-4.3301,0.5000) circle (2.15pt);
\fill[muted!62] (-1.7321,0.0000) circle (2.15pt);
\fill[muted!62] (-2.5981,0.5000) circle (2.15pt);
\fill[ink] (0.0000,0.0000) circle (5.6pt);
\node[fill=deep,rounded corners=.75pt,inner sep=0pt,minimum size=9pt,text=white,font=\sffamily\bfseries\scriptsize] at (-0.8660,0.5000){1};
\fill[burn] (1.7321,0.0000) circle (4.2pt);
\fill[burn] (0.8660,0.5000) circle (4.2pt);
\fill[burn] (3.4641,0.0000) circle (4.2pt);
\fill[burn] (2.5981,0.5000) circle (4.2pt);
\fill[burn] (5.1962,0.0000) circle (4.2pt);
\fill[burn] (4.3301,0.5000) circle (4.2pt);
\fill[burn] (6.0622,0.5000) circle (4.2pt);
\fill[muted!62] (-4.3301,-1.5000) circle (2.15pt);
\fill[muted!62] (-5.1962,-1.0000) circle (2.15pt);
\fill[muted!62] (-2.5981,-1.5000) circle (2.15pt);
\fill[muted!62] (-3.4641,-1.0000) circle (2.15pt);
\node[fill=deep,rounded corners=.75pt,inner sep=0pt,minimum size=9pt,text=white,font=\sffamily\bfseries\scriptsize] at (-0.8660,-1.5000){2};
\fill[muted!62] (-1.7321,-1.0000) circle (2.15pt);
\fill[burn] (0.8660,-1.5000) circle (4.2pt);
\fill[burn] (0.0000,-1.0000) circle (4.2pt);
\fill[burn] (2.5981,-1.5000) circle (4.2pt);
\fill[burn] (1.7321,-1.0000) circle (4.2pt);
\fill[burn] (4.3301,-1.5000) circle (4.2pt);
\fill[burn] (3.4641,-1.0000) circle (4.2pt);
\fill[burn] (5.1962,-1.0000) circle (4.2pt);
\fill[muted!62] (-3.4641,-3.0000) circle (2.15pt);
\fill[muted!62] (-4.3301,-2.5000) circle (2.15pt);
\fill[muted!62] (-1.7321,-3.0000) circle (2.15pt);
\fill[muted!62] (-2.5981,-2.5000) circle (2.15pt);
\node[fill=deep,rounded corners=.75pt,inner sep=0pt,minimum size=9pt,text=white,font=\sffamily\bfseries\scriptsize] at (0.0000,-3.0000){4};
\fill[muted!62] (-0.8660,-2.5000) circle (2.15pt);
\fill[burn] (1.7321,-3.0000) circle (4.2pt);
\fill[burn] (0.8660,-2.5000) circle (4.2pt);
\fill[burn] (3.4641,-3.0000) circle (4.2pt);
\fill[burn] (2.5981,-2.5000) circle (4.2pt);
\fill[burn] (4.3301,-2.5000) circle (4.2pt);
\fill[muted!62] (-2.5981,-4.5000) circle (2.15pt);
\fill[muted!62] (-3.4641,-4.0000) circle (2.15pt);
\fill[muted!62] (-0.8660,-4.5000) circle (2.15pt);
\fill[muted!62] (-1.7321,-4.0000) circle (2.15pt);
\node[fill=deep,rounded corners=.75pt,inner sep=0pt,minimum size=9pt,text=white,font=\sffamily\bfseries\scriptsize] at (0.8660,-4.5000){6};
\fill[muted!62] (0.0000,-4.0000) circle (2.15pt);
\fill[burn] (2.5981,-4.5000) circle (4.2pt);
\fill[burn] (1.7321,-4.0000) circle (4.2pt);
\fill[burn] (3.4641,-4.0000) circle (4.2pt);
\fill[muted!62] (-2.5981,-5.5000) circle (2.15pt);
\fill[muted!62] (-0.8660,-5.5000) circle (2.15pt);
\fill[muted!62] (0.8660,-5.5000) circle (2.15pt);
\fill[burn] (2.5981,-5.5000) circle (4.2pt);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.48\linewidth}
{\sffamily\bfseries\color{ink}The extremal strategy at round 7}\par\medskip
\textcolor{deep}{\textbf{Numbered squares}} mark the seven protections in
order. The black dot is the initial fire. The
\textcolor{burn}{\textbf{orange dots}} are all later ignitions. Gray dots
are vertices still safe in the distance-seven ball.
\[
\begin{array}{c@{\;\;}rrrrrrrr}
 t&0&1&2&3&4&5&6&7\\
 \text{New}&1&2&3&4&5&6&7&8\\
 \text{Total}&1&3&6&10&15&21&28&36
\end{array}
\]
Protecting the two sides in turn keeps the fire inside a wedge.
The proof of optimality allows the firefighter to place protections
arbitrarily far in advance.
\end{minipage}

\medskip
\lead{Context}
Messinger's conjecture~\cite[Section~5]{bmp} appears as Conjecture~5 of
Gaven\v{c}iak, Kratochv\'{\i}l and Pra{\l}at~\cite{gkp}. They gave the
two-ray strategy above, which saves two thirds of the grid. We prove
its optimality. Dean et al.~\cite{dean} showed that one extra protection
on a single round suffices for containment. Our lower bound also implies
Conjecture~5.3 of Burgess, Marcoux and Pike~\cite{bmp}. With movement
limited to \(d\) edges per turn, their Lemma~5.2 and our Theorem~\ref{thm:main}
give the exact requirement of two firefighters for every \(d\ge2\).

\lead{Proof idea}
Track six directions of growth. We show that in every round at least
four of them advance. The difficulty is that a single guard can stop
several advances, and a stopped direction can restart. The proof
assigns each guard at most once. If three directions ever stalled
together, their assigned guards would leave a gap wide enough for extra
fire to spread. Blocking that fire would require at least one more
guard than the firefighter has.
\newpage

\section{The grid and the matching strategy}\label{sec:wedge}
The vertices are integer triples \(v=(x,y,z)\) with \(e(v)=x+y+z\in\{0,1\}\).
From a vertex with \(e=0\) one adds \(1\) to one coordinate. From \(e=1\)
one subtracts \(1\) from one coordinate. Projecting the three positive
axes to unit vectors \(120^\circ\) apart gives the honeycomb. By symmetry
the initial fire is at \(o=(0,0,0)\). Each burning vertex stays burning.

The distance from \(o\) is \(|x|+|y|+|z|\). Indeed, every step changes
one coordinate by one, and the required positive and negative steps
can be interleaved starting with a positive step, since the two counts
differ by \(e\). This also gives a shortest path along which each coordinate
moves monotonically.

\lead{A strategy attaining the bound}
In our coordinates the strategy of~\cite[Theorem~3 and Figure~4(a)]{gkp}
protects the following vertices in odd and even rounds respectively.
\[
  (-k,k,1) \quad(t=2k+1,\ k\ge0),\qquad
  (k,-1,1-k)\quad(t=2k,\ k\ge1).
\]
Each protection is at distance \(t\), hence legal. A first step out of
\(y\ge0,\ z\le0\) must either raise \(z\) to \(1\) with \(y\ge0\) or lower
\(y\) to \(-1\) with \(z\le0\). The two lists contain exactly these exit
vertices, all protected by the earliest possible arrival. Conversely,
every vertex inside the wedge has a monotone shortest path inside it,
and burns at its ordinary distance.

Put \(j=y\) and \(k'=-z\) in the wedge. For \(e=0\) the distance is
\(2\max(j,k')\), so the shell at \(t=2k\) contains
\((k+1)^2-k^2=2k+1\) vertices. For \(e=1\) the distance is
\(\max(2j-1,2k'+1)\), and the shell at \(t=2k+1\) contains
\((k+2)(k+1)-(k+1)k=2k+2\). Each guard is adjacent to an interior vertex one step nearer the
origin, so all \(t\) guards placed by round \(t\) border the old fire.
Together with the \(t+1\) new ignitions they account for its entire
exterior boundary. This gives equality in both counts of
Theorem~\ref{thm:main}.

\begin{corollary}\label{cor:saved}
Among all vertices at distance at most \(r\) from the origin, the
largest possible number that never burn is exactly \(r^2\).
One strategy realizes this simultaneously for every integer \(r\ge0\).
The optimal surviving rate is \(2/3\).
\end{corollary}
\begin{proof}
For \(t\ge1\) there are \(3t\) vertices at distance \(t\).
Indeed, for \(t=2k\) the positive coordinates sum to \(k\) and the
negative ones to \(-k\). There are \(3(k+1)\) triples with one positive
coordinate and \(3(k-1)\) with two. For \(t=2k+1\) the corresponding
sums are \(k+1,-k\), giving \(3(k+1)\) and \(3k\) triples.

Every vertex burned by round \(r\) lies in the radius-\(r\) ball.
By Theorem~\ref{thm:main} the number saved there is therefore at most
\[
       1+\frac{3r(r+1)}{2}-\frac{(r+1)(r+2)}{2}=r^2.
\]
Under the wedge strategy each vertex in the wedge burns at its
ordinary distance and every other vertex stays safe forever.
The surviving rate is the lower limit of the fraction saved in these
balls as \(r\to\infty\)~\cite[Section~3]{gkp}. The wedge attains the
maximum at every radius, and \(r^2/(1+3r(r+1)/2)\to2/3\).
\end{proof}

\section{Six directions of spread}\label{sec:fronts}
Let \(F_t\) be the set of vertices first ignited at time \(t\), with
\(F_0=\{o\}\), and let \(\B_t=\bigcup_{0\le j\le t}F_j\).
Call a protected vertex a \emph{guard}. Its \emph{first threat} is the first
round in which a burning neighbor could ignite it, regardless of the round
in which it was protected. Set the first threat to \(+\infty\)
if no neighbor ever burns. A first threat at \(t\) has a neighbor in
\(F_{t-1}\), and the guard must have been placed by round \(t\).
Both an ignition and a first threat at \(t\) have an incoming path of length
\(t\) whose earlier vertices ignited at their respective step numbers.
In particular \(e\) at the endpoint equals \(\pi_t=t\bmod 2\).

Equivalently, fix the whole play and delete all vertices that are ever
protected. Ignition times equal distances from \(o\) in the remaining
graph. Indeed, every actual incoming path survives deletion, and the fire
travels along every surviving path in at most its length. In particular
we can follow a proposed path until its first guard, irrespective of
when that guard was placed.

Use indices modulo six. Initially list the signed coordinates in the order
\[
               +x,\quad -y,\quad +z,\quad -x,\quad +y,\quad -z.
\]
If direction \(i\) uses coordinate \(X_i\) with sign \(\sg_i\in\{1,-1\}\),
put \(q_i(v)=\sg_i(2X_i-e(v))\). The names of the directions may later
be rotated or reflected, carrying their signs with them. Every step changes
each \(q_i\) by one in absolute value. We have
\begin{equation}\label{eq:relation}
 q_{i+3}=-q_i,\qquad q_{i-1}+q_{i+1}=q_i+\sg_i e.
\end{equation}

For \(t\ge1\), define the next level in direction \(i\) and the number of
new fires on it by
\[
 c_i(t)=1+\max_{v\in\B_{t-1}}q_i(v),\qquad
 n_i(t)=|\{v\in F_t:q_i(v)=c_i(t)\}|.
\]
Set \(c_i(0)=0\), \(n_i(0)=1\). Every ignition or first threat
at \(t\ge1\) satisfies \(q_i\le c_i(t)\) for all \(i\), since it has a
neighbor in \(\B_{t-1}\). Call \(i\) \emph{active} at \(t\) if
\(n_i(t)>0\), and \emph{inactive} otherwise. With brackets denoting
indicators, the update is
\begin{equation}\label{eq:advance}
 c_i(t+1)=c_i(t)+\ind{n_i(t)>0},\qquad \lambda_i(t)=t-c_i(t).
\end{equation}
The lag \(\lambda_i\) is nondecreasing. At an active time \(c_i(t)\equiv
t\pmod2\), so the lag is even. An active run is a maximal consecutive
interval of active times, possibly starting at zero. A run beginning
after zero is a \emph{revival}. The first inactive time following a run
has \(c_i(t)\equiv t\pmod2\), so the next time is inactive as well.
Thus a revival occurs at time at least \(3\), with lag at least \(2\).

\lead{The main estimate}
Write
\begin{equation}\label{eq:G}
 G(t)=\sum_{i=0}^5 c_i(t)-4t,\qquad
 G(t+1)-G(t)=\#\{\text{active directions at }t\}-4.
\end{equation}
We will show that at least four directions advance in every round.
Thus \(G\) never decreases. The four need not be the same from round
to round, since a direction that stalls can restart.

\subsection{Assigning guards to directions}
Write \(p_i=[\sg_i=1]\), \(\rho_i(t)=c_i(t)\bmod 2\) and
\(\alpha_i(t)=-\sg_i\rho_i(t)\). Define
\[
 H_i(c)=\left\lfloor\frac{c+1-p_i}{2}\right\rfloor,
 \qquad 2H_i(c_i(t))=c_i(t)+\alpha_i(t).
\]
From a vertex on an active level, the forward neighbors are the ones that
increase \(q_i\). There are two if \(c_i(t)\bmod 2=p_i\), and one otherwise.
In the two-neighbor case, sites on the level are ordered by one free
integer coordinate, and the two targets have consecutive indices in
the next level. Thus any \(n>0\) sites have at least \(n+1\) targets.
In the one-neighbor case the map is injective. Consequently an active
level sends at least
\[
             n_i(t)+H_i(c_i(t)+1)-H_i(c_i(t))
\]
distinct targets to the next level. Their \(q_i\) is one greater than
the maximum on \(\B_t\), so each target either ignites or is first
threatened at \(t+1\). If protected it gives a \emph{claim} in direction \(i\).

\begin{lemma}\label{lem:sharing}
At time \(t\ge2\), an ignition or a first threat can attain at most two
of the levels \(q_i=c_i(t)\), and if two, their indices are adjacent.
For an adjacent pair, there is at most one common vertex at those levels.
\end{lemma}
\begin{proof}
Opposites are impossible since both levels are positive. Suppose that
two directions of the same sign attain their levels. Along an incoming
path, the penultimate vertex attains both old maxima. Its predecessor
has smaller values in both directions, by parity and the old maxima.
Thus the last two steps increase both \(q\)'s. One step adds to a
coordinate and one subtracts. For two positive directions the addition
would have to raise two coordinates at once. For two negative directions
the subtraction would have to lower two at once. This leaves only adjacent pairs. Two specified signed
levels fix the parity and two coordinates, hence the third coordinate too.
\end{proof}

Two adjacent directions \emph{share} at \(t\) if a vertex in \(F_t\)
attains both levels. Give each such pair one credit, to the direction
whose current active run began later. On a tie give it to \(i\) on the
pair \((i,i+1)\) in the original order. Keep this convention under any
relabeling. Denote the credits received by \(E_i(t)\).
At \(t=0\) all six pairs share, with one credit per direction.
At \(t=1\) each neighbor of the origin lies on three consecutive levels,
so each live triple contributes two credits. All runs still present
began at zero, and \(E_i(1)\le1\). At later times Lemma~\ref{lem:sharing}
ensures \(E_i(t)\le n_i(t)\). For \(t\ge2\),
\begin{equation}\label{eq:union}
 |F_t|\ \ge\ \sum_i(n_i(t)-E_i(t)),
\end{equation}
since the right side counts the union of all six sets of new fires on
their respective levels.

\begin{lemma}[Guard assignment]\label{lem:ledger}
One can assign guards at their first threats to at most one direction
each, always to a claim, so that the cumulative numbers \(D_i(t)\)
assigned by time \(t\) satisfy
\begin{equation}\label{eq:ledger}
 0\le D_i(t)\le H_i(c_i(t)),\qquad
 n_i(t)-E_i(t)\ge H_i(c_i(t))-D_i(t).
\end{equation}
Equality \(D_i(t)=H_i(c_i(t))\) holds whenever \(i\) is inactive or
begins an active run at \(t\).
\end{lemma}
\begin{proof}
Start with \(D_i(0)=0\). A target with two claims at \(t+1\) arises
from two active directions at \(t\). Tracing back one step, its parent
must be common to both levels at \(t\), since both advanced and each
\(q\) changes by one. Cancel the claim in the direction that has the
pair's credit at \(t\). In the exceptional first round a protected
neighbor gives three claims. Cancel two, one for each of the two
adjacent pairs, using the two distinct credits at time zero.

For \(i\) active at \(t\), the number of its cancellations plus \(E_i(t+1)\)
is at most \(E_i(t)\). Indeed, a shared pair giving \(i\) credit at \(t+1\)
cannot involve a newly revived neighbor, since that neighbor would
receive the credit. Both directions therefore advanced. The common
parent existed at \(t\) and the credit went to the same direction.
A single pair cannot pay for both a cancellation and a live target,
because its common target at \(t+1\) is unique. This uniqueness
also holds in the first round, as the two signed levels fix the vertex.

If \(a_i\) claims remain for \(i\), the forward target count now gives
\[
 n_i(t+1)-E_i(t+1)\ \ge\ n_i(t)-E_i(t)
 +H_i(c_i(t+1))-H_i(c_i(t))-a_i .
\]
Add \(a_i\) to \(D_i\), discarding just enough new assignments, if
needed, to cap the result at \(H_i(c_i(t+1))\). This never removes an
older assignment. At the cap, \(n_i(t+1)\ge E_i(t+1)\) suffices.
If \(i\) was inactive at \(t\), the induction hypothesis already gives
\(D_i(t)=H_i(c_i(t))\). Both stay fixed through \(t+1\), even on a
revival. This proves the assertions by induction.

We will also use one consequence. If \(i\) is active at \(t\), then
from \(t+1\) through its first ensuing stop, or any earlier cutoff,
at most \(E_i(t)\) of its claims can be assigned elsewhere. Each such
transfer needs a cancellation, and the cancellation bounds telescope.
\end{proof}

Fix this assignment, breaking ties at the cap arbitrarily.
Use doubled counts and write, for any index set \(I\),
\begin{equation}\label{eq:budget}
 d_i=2D_i,\qquad d_I=\sum_{i\in I}d_i,\qquad B(t)=2t-\sum_i d_i(t)\ge0.
\end{equation}
In a subscript such as \(d_{45}\) the digits list the members of \(I\).
Each \(d_i\) is nondecreasing. At most \(B(t)/2\) guards first threatened
by \(t\) are unassigned, since at most \(t\) protections have been placed.
In particular a known unassigned guard by \(t\) reduces the available
upper bound for \(\sum_i d_i(t)\) by two. We never assume \(B(t)\) is
nondecreasing.

\subsection{How the neighboring levels constrain a direction}
Suppress time arguments at a common time \(t\ge1\). With \(j=i-1\)
and \(k=i+1\), the old fire point with \(q_i=c_i-1\) has parity \(1-\rho_i\).
Its \(q_j\) is at most \(c_j-1-[\rho_j\ne\rho_i]\), and likewise for
\(q_k\). By \eqref{eq:relation},
\begin{equation}\label{eq:support}
 c_j+c_k-c_i\ \ge\ p_i+[\rho_i\ne p_i]
       +[\rho_j\ne\rho_i]+[\rho_k\ne\rho_i].
\end{equation}

For active \(i\), give each neighbor \(j\) a term
\[
 \eta_{ij}=
 \begin{cases}
   +1 &\text{if they share and \(i\) receives the credit},\\
   -1 &\text{if they share and \(j\) receives the credit},\\
   [\rho_j=\pi_t]&\text{if they do not share}.
 \end{cases}
\]
For inactive \(i\) set \(\eta_{ij}=[\rho_i\ne\rho_j]\).
\begin{lemma}\label{lem:width}
For each \(i\) at time \(t\ge1\), with neighbors \(j,k\),
\begin{equation}\label{eq:strain}
 d_i\ \ge\ 2c_i-c_j-c_k+\eta_{ij}+\eta_{ik}
             +2[i\text{ inactive}][\rho_i=1-p_i].
\end{equation}
In a sum over consecutive directions each internal pair contributes
a nonnegative total. A negative contribution on a boundary requires
sharing.
\end{lemma}
\begin{proof}
For inactive \(i\) use \(d_i=c_i-\sg_i\rho_i\) and
\eqref{eq:support}, noting \(2H_i(c_i)=c_i-p_i+[\rho_i\ne p_i]\).

For active \(i\), among its \(n_i\) new fires the largest possible
\(q_j\) is bounded by \(c_j-\delta_j\), where \(\delta_j\) is zero on
sharing, one on a parity mismatch, and two otherwise. Define \(\delta_k\)
the same way. Along the level \(q_i=c_i\), the possible \(q_j\)'s
are spaced by two and \(q_j+q_k=c_i+\sg_i\pi_t\). Hence
\[
 2 n_i\le 2+c_j+c_k-c_i-\sg_i\pi_t-\delta_j-\delta_k .
\]
Use \(2n_i\ge c_i-\sg_i\pi_t-d_i+2E_i\) from \eqref{eq:ledger}.
The terms \(\delta_j+\delta_k-2+2E_i\) give exactly
\(\eta_{ij}+\eta_{ik}\). When both directions share, their two signs
cancel in a sum. All other pairs contribute nonnegative terms.
\end{proof}

\lead{Isolated directions}
An active \(i\) whose neighbors are inactive and with \(c_i=t\) must
have \(d_i\ge2\). Each neighbor either has \(c_j\le t-1\) or contributes
\(+1\) in \eqref{eq:strain}. In fact any isolated active direction of
negative sign has \(d_i\ge2\). If it has ever been inactive,
\(2H_i(c_i)\ge2\) at that earlier time.

\section{The first round with fewer than four advances}\label{sec:drop}
\begin{prop}\label{prop:g}
At least four directions are active in every round. Consequently
\(G(t)\ge3\) for all \(t\ge2\).
\end{prop}
At time \(1\) at least two neighbors of the origin burn. Between them
they attain at least five of the six levels, so \(G(2)\ge3\).
The second assertion follows from the first by \eqref{eq:G}.

\lead{Why four directions suffice}
Suppose the proposition holds. Let \(N_t\) count guards first threatened
by round \(t\), and write \(\partial\B_{t-1}\) for the unburned neighbors of
the old fire. They are precisely these guards and the new fires \(F_t\).
Since \(\sum_iD_i(t)\le N_t\), equations \eqref{eq:union} and \eqref{eq:ledger}
give, for \(t\ge2\),
\[
 2|\partial\B_{t-1}|=2|F_t|+2N_t\ge\sum_i(c_i+\alpha_i)
              =4t+G(t)+\sum_i\alpha_i.
\]
Only the three positive directions can give a negative \(\alpha_i\).
A sum of \(-3\) would put all positive levels at odd values and all
negative ones at even values. Four active directions must include both
signs at parity \(\pi_t\), excluding that possibility. The left side is
even, so \(|\partial\B_{t-1}|\ge2t+1\) and \(|F_t|\ge2t+1-N_t\ge t+1\).
These bounds hold directly for \(t=1\). Summing and using
Section~\ref{sec:wedge} proves Theorem~\ref{thm:main}.

\subsection{Restrictions on a first failure}
Suppose instead that \(T\ge2\) is the first time with fewer than four
active directions. By \eqref{eq:G}, \(G(t)\ge3\) for \(2\le t\le T\).

\lead{Opposite directions}
For \(1\le t\le T\) we have
\begin{equation}\label{eq:opp}
                      c_i(t)+c_{i+3}(t)\ge t+1.
\end{equation}
This holds at \(1\). The surplus can decrease only if both opposites
\(i,k=i+3\) are inactive at some \(t<T\). Then \(t\ge2\) and the other
four are active. Sum \eqref{eq:strain} over those four, retaining the
two unshared edge terms at each inactive direction. Add
\(d_i+d_k=c_i+c_k+\alpha_i+\alpha_k\) and use \eqref{eq:budget} to get
\[
 2(c_i+c_k)\ge2t+G(t)+\alpha_i+\alpha_k+
                  2[\rho_i=\pi_t]+2[\rho_k=\pi_t]\ge2t+3.
\]
Indeed \(\alpha_i+\alpha_k\) can be negative only if the two parities
differ. Thus \(c_i+c_k\ge t+2\) before any decrease, proving \eqref{eq:opp}.

For an active direction \(k\) at a given time, write \(r_k\) for the start
of its present run and \(L_k\) for its current lag. If its opposite \(i\)
is inactive, or has a positive run start \(r_i\ge r_k\), then
\begin{equation}\label{eq:date}
                d_i\ge2H_i(L_k+1)=L_k+1-\sg_i .
\end{equation}
Indeed at that inactivity or revival we have \(c_i\ge L_k+1\)
by \eqref{eq:opp}, the cap is attained, and \(L_k\) is even.
For two active opposites at least one orientation of \eqref{eq:date}
holds, even when both run starts are zero, since then the positive
direction satisfies it.

\lead{The number and order of the stops}
At \(T\) an alternating triple of inactive directions is impossible.
Let \(P\) sum their levels, \(Q\) sum the other three, and \(p\) be
the common value of \(p_i\) for the triple. Strain \eqref{eq:strain}
on the complement has no negative edge terms. Thus
\[
     2T\ge P-3p+2Q-2P\ge8T+6-3P-3p,\qquad P\ge2T+2-p .
\]
For \(p=0\) the inactive costs give \(P\le2T\).
For \(p=1\) each complementary direction is negative and either inactive
or isolated. Each costs at least two, so \(P\le2T-3\). Both are impossible.
Four or more inactive levels would sum to at least \(2T+3\), requiring
all three positive directions to be inactive to fit the budget. That
would include a forbidden alternating triple.

Up to rotation and reflection the three inactive directions are now
either \(\{0,1,3\}\) or \(\{0,1,2\}\). Keep the original signs and credit
convention attached to their directions when relabeling.

\lead{The separated pattern}
Suppose \(0,1,3\) are inactive. Evaluate all quantities at \(T\),
putting \((X,A,Y)=(c_0,c_1,c_3)\) and \(Z=L_4+L_5\).
Strain on \(4,5\) gives \(d_{45}\ge2T-Z-X-Y\), while
\(d_0+d_3\ge X+Y-1\) since the signs are opposite. Thus
\(d_2+d_1\le Z+1\), hence \(d_2+d_1\le Z\) by evenness.
By \eqref{eq:date}, \(d_1\ge L_4+1-\sg_1\). Therefore
\[
 d_2\le L_5-1-\sg_2,\qquad d_5\ge L_2+1-\sg_5\ge L_2,
\]
using \eqref{eq:date} on \(2,5\). Also \(A\le Z\), since if \(d_1<A\)
then \(2\) is isolated and negative, with \(d_2\ge2\). From
\(G(T)\ge3\) and \(Y\le T\) it follows that \(X\ge L_2+3\).
Yet \(d_2\ge2T-2L_2-A-Y\) by \eqref{eq:strain}, and the three inactive
costs total at least \(X+A+Y-2\). Adding \(d_5\) and applying the budget
gives \(X+d_5\le2L_2+2\), a contradiction.

\section{Three consecutive stops}\label{sec:triple}
The remaining possibility at \(T\) has \(I=\{0,1,2\}\) inactive and
\(J=\{3,4,5\}\) active. The outer directions of \(I\) are \(0,2\).
Write
\[
 \begin{gathered}
 \sg=\sg_0=\sg_2=\sg_4,\qquad p=(1+\sg)/2,\qquad
 \epsilon_t=[\pi_t=p],\\
 (X,A,Y)=(c_0,c_1,c_2)(T),\qquad
 (L,N,M)=(L_3,L_4,L_5),\qquad Z=L+M.
 \end{gathered}
\]
For \(i\in J\) let \(r_i\) denote the start of its final active run
through \(T\). We will find a continuous advance by one outer direction,
long enough that the fire can spread sideways and then forward.

\subsection{A bound on the middle direction}
Whenever \(0,2\) are inactive and \(3,4,5\) in their final runs, sum
\eqref{eq:strain} on \(J\). Adding the inactive costs for \(0,2\)
cancels their levels, giving
\begin{equation}\label{eq:terminal}
 B(t)+d_1(t)\le Z-P(t),\quad
 P(t)=\sum_{i\in\{0,2\}}\big(-\sg\rho_i(t)+[\rho_i(t)=\pi_t]\big).
\end{equation}
Each summand is \(1-p\) if \(\pi_t=p\). Otherwise it is \(1-p\) plus
one for a parity match with \(t\), minus one for a mismatch.
Set \(C=Z-1+p\). Since \(P(T)\ge1-\sg-2\) and
\(d_1(T)\ge A-(1-p)\), we have \(A\le C+2\).

Choose \(\tau=T\) if \(P(T)\ge1-\sg\) and \(\tau=T-1\) otherwise.
In the second case, both outer levels have the wrong parity at \(T\),
so neither advanced at \(T-1\). By minimality of \(T\) all four
others advanced then, and \(\pi_{T-1}=p\). Since at least five directions
advance in round 1, the two stops cannot both occur then. Thus
\(\tau\ge2\) and \eqref{eq:terminal} holds at \(\tau\) in both cases, giving
\begin{equation}\label{eq:end}
 \begin{gathered}
 (c_0,c_2)(\tau)=(X,Y),\quad P(\tau)\ge1-\sg,\\
 B(\tau)+d_1(\tau)\le Z-1+\sg,\qquad c_1(\tau)\le C+1.
 \end{gathered}
\end{equation}
For the last bound use the inactive cost if \(\tau=T\) and
\(c_1(\tau)=A-1\) otherwise.

For \(t<\tau\), we have \(c_1(t)\le C\). If active at \(t\), direction 1
advances by \(\tau\). If inactive, it pays \(d_1(t)\ge c_1(t)-(1-p)\)
by \(\tau\). Thus \(C\ge c_1(1)=1\) and \(Z>0\). Also
\begin{equation}\label{eq:middle}
 c_1(t)-\eta_{j1}(t)\le C\quad(j=0,2,\ 1\le t\le\tau-2),
\end{equation}
since a negative edge term requires \(1\) active, giving
\(c_1(t)+1=c_1(t+1)\le C\).

\subsection{Which direction stops last?}
Reflect about \(1,4\) if necessary so \(s=r_3\ge r_5\).
As \(Z>0\), we have \(L\ge2\) and \(s\ge3\). We have yet to rule out
a stop of \(4\) after \(s\). Put
\begin{equation}\label{eq:sdata}
 \begin{gathered}
  (x,a,y)=(c_0,c_1,c_2)(s),\quad
  (\ell,h,\nu)=(\lambda_0,\lambda_2,\lambda_4)(s),\\
  y=G(s)+\ell+\nu+Z-a,\qquad a\ge\nu+1 .
 \end{gathered}
\end{equation}
The last line follows by summation and \eqref{eq:opp} for \(1,4\).

For \(i\in I\) let \(f_i=s+u_i\) be its first inactive time at or after
\(s\), allowing \(u_i=0\). Once this stop has occurred, even if \(i\)
later restarts, its cost is at least
\[
             d_i(f_i)\ge c_i(s)+u_i-p_i.
\]
We retain \(d_J(s)\) in later budgets. One correction counts the
cost of breaking a shared pair. Write
\[
 \delta_*=[\ell\text{ even}],\qquad \Delta=\delta_*-\eta_{50}(s).
\]
Then \(\Delta\) is zero or two. If two, \(0,5\) share at \(s\)
with credit at \(0\). The unique common forward neighbor raises the
positive coordinate at \(e=0\) or lowers the negative one at \(e=1\).
Sharing continues until this target is guarded, necessarily by \(f_0\)
since \(5\) continues and \(0\) stops. On that step the guard is first
threatened, and the claim for \(0\) is canceled. Either \(d_5\)
increases by two after \(s\) or the guard remains unassigned.
Hence
\begin{equation}\label{eq:retained}
           d_I(t)+d_J(s)+\Delta[t\ge f_0]\le2t \qquad(s\le t\le T).
\end{equation}

Subtract the three discounts \(\sum_{i\in I}p_i=1+p\) and put
\begin{align}
 W&=x+a+y-2s+d_J(s)+\Delta-(1+p)\notag\\
  &=G(s)+Z+\nu-s+d_J(s)+\Delta-(1+p).\label{eq:W}
\end{align}
We have \(d_3(s)=s-L+\sg\pi_s\) at the revival. Strain on \(4,5\)
gives
\[
 d_{45}(s)\ge c_4(s)+c_5(s)-c_3(s)-x-1+\eta_{50}(s).
\]
Substitute, using \(G(s)\ge3\) and \(1+\sg\pi_s-p=\epsilon_s\).
Then
\begin{equation}\label{eq:Wlow}
       W\ge L+\ell+\delta_*+\epsilon_s\ge3.
\end{equation}

Let \(w=\max_i u_i\) over \(I\). At \(s+w\) all three costs are due.
By \eqref{eq:retained},
\[
                       2w\ge u_0+u_1+u_2+W.
\]
Thus the last stop is unique and comes at least three rounds after
the second. It cannot be \(1\), since \(u_1<W\). This is immediate
if \(u_1=0\). Otherwise \(1,5\) are active at \(s\). Support
\eqref{eq:support} at \(0\), with \(\xi=\rho_0(s)\), gives
\[
 a+\ell-M+\delta_*
 \ge1+p+[\xi\ne p]+[\xi\ne\pi_s]\ge 2+p-\epsilon_s .
\]
Hence \(u_1\le A-a\le C+2-a\le L+\ell+\delta_*+\epsilon_s-1<W\).

Let \(j\) be the last direction and \(k\) its neighbor in \(J\).
Let \(m\) be the second stop time, so \(s\le m\le T-3\le\tau-2\).
By \(m\) the other two stops have cost at least the sum of their
levels at \(s\), plus \(m-s\), minus their combined discount of one.
Since \(c_j(m)=c_j(s)+m-s\), \eqref{eq:retained} gives
\[
 W\le c_j(m)-d_j(m)-p+\Delta[j=0].
\]
Both \(j,k\) are active throughout \([s,m]\). Sharing at \(m\) traces
back to \(s\) with unchanged credit, so
\(\eta_{jk}(m)\ge-\eta_{kj}(s)\). Apply \eqref{eq:strain} to \(j\)
at \(m\), using \eqref{eq:middle} and \(C=Z-1+p\), to obtain
\begin{align*}
 W&\le \lambda_j(s)+Z-\lambda_k(s)-1+\eta_{kj}(s)+\Delta[j=0]\\
  &\le \lambda_j(s)+Z-\lambda_k(s).
\end{align*}
For \(j=0\) this is \(L+\ell\), impossible since then \(\ell\) is even
and \eqref{eq:Wlow} gives at least \(L+\ell+1\). Thus \(j=2\) and
\begin{equation}\label{eq:chain}
        L+\ell+\delta_*\le W\le c_2(m)-d_2(m)-p\le h+M.
\end{equation}
In particular the remaining doubled capacity satisfies
\begin{equation}\label{eq:R}
 R:=2H_2(c_2(m))-d_2(m)=c_2(m)-d_2(m)-p+1-\epsilon_m>L+\ell.
\end{equation}
For even \(\ell\) use \(\delta_*=1\). For odd \(\ell\) use evenness
of \(R,L\).

\subsection{Where the run began}
Let \(b\) be the start of the active run of \(2\) containing \([s,m]\).
We show that \(b>r_5\). By \eqref{eq:strain} on \(4\) at \(s\),
\(d_4(s)\ge Z-2\nu-2\). Substituting this and \(d_3(s)\) into
\eqref{eq:W}, using \(G(s)\ge3\) and \(\Delta\ge0\), gives
\begin{equation}\label{eq:base}
      h+M\ge W\ge M+Z-\nu-1+d_5(s).
\end{equation}
Since \(\nu+1\le a\le C\), we get
\(d_5(s)\le h-(1-p)<h+1-\sg_5\).
The run starts \(b,r_5\) cannot both be zero, as \(h+M\ge L\ge2\).
Thus \eqref{eq:date} at \(s\) forces \(b>r_5\).

In particular \(b\) is a revival, and \(5\) has lag \(M\) there.
By opposition, \(\lambda_0(b)\le\ell\), and \eqref{eq:chain},
\begin{equation}\label{eq:aperture}
 c_2(b)\ge M+1,\qquad c_0(b)\ge c_2(b)+h-\ell\ge L+1 .
\end{equation}
For every guard first threatened by \(\tau\),
\[
  q_1\le c_1(\tau)\le Z+p,\qquad q_0+q_2=q_1-\sg e\le Z+1.
\]
Consequently a guard with \(q_2>c_2(b)\) first threatened by \(\tau\)
cannot be assigned to \(0\). Its threat comes after \(b\), and
\(q_0<c_0(b)\). Nor can it be assigned to \(5\), since \(q_5=-q_2<0\).

\section{Spreading sideways and forward}\label{sec:geometry}
Direction \(2\) advances throughout \([b,m]\) with lag \(h\), and \(3\)
advances from \(s\) through \(\tau\), where \(b\le s\le m\le\tau-2\).
At \(\tau\), direction \(2\) is inactive at level \(Y\). We show that
some fire must reach that level by then.

\subsection{A free row and time to use it}
Let \(f\) be the first inactive time of \(1\) at or after \(b\).
Then \(b\le f\le f_1\le m\). Let \(\mathcal U\) consist of guards first
threatened in \((f,\tau]\) that are unassigned or assigned to \(1\).
By \eqref{eq:budget},
\[
 2|\mathcal U|\le Q:=B(\tau)+d_1(\tau)-d_1(f).
\]
We need the following two bounds.
\begin{equation}\label{eq:choices}
 Q\le L+\ell-1-(f-b)-\epsilon_f,\qquad
                    \tau-Y-h\ge Q+2.
\end{equation}

For the first, support \eqref{eq:support} at \(0\) at time \(b\)
gives \(c_1(b)\ge M-\ell+p+[\pi_b\ne\rho_1(b)]\).
Indeed the two mismatch terms cover the indicated mismatch.
Since \(c_1(f)=c_1(b)+f-b\), the inactive cost gives
\[
 d_1(f)=c_1(f)-(1-p)+[\rho_1(f)=p]
         \ge M-\ell+\sg+(f-b)+\epsilon_f .
\]
If \(f>b\), then \(\rho_1(f)=\pi_f\). If \(f=b\), use the mismatch
term. The first bound now follows by \eqref{eq:end}.

For the second bound, first suppose \(N>\nu\). Then \(s<r_4\le\tau\),
so the revival at \(r_4\) gives \(d_4(\tau)\ge r_4-N-1\ge s-N\). Apply \eqref{eq:strain}
separately to \(3,5\) at \(\tau\), bounding each term facing \(4\)
below by \(-1\). Add the inactive costs for \(0,2\). By the budget,
\[
 s+N+d_1(\tau)\le d_4(\tau)+2N+d_1(\tau)
 \le2Z+2-P(\tau)\le2Z+2p.
\]
Yet \(d_1(\tau)\ge a-(1-p)\) since \(f_1\le m\). By \eqref{eq:base},
\(h\ge Z-\nu-1\), so \eqref{eq:sdata} and \(G(s)\ge3\) give
\(s+d_1(\tau)\ge2Z+1+p+\ell\), impossible since \(N\ge1\) and \(p\le1\).
Thus \(N=\nu\). Now \eqref{eq:strain} on \(4,5\) gives
\[
 d_{45}(\tau)\ge \tau-\nu-M+L-X-1+[\rho_0(\tau)=\pi_\tau].
\]

Add \(d_3(s)=s-L+\sg\pi_s\) and the two inactive costs for \(0,2\)
to the bound on \(d_{45}(\tau)\). Using \([\rho_2(\tau)=\pi_\tau]\le1\),
\[
 2\tau-B(\tau)-d_1(\tau)\ge
 Y+s+\tau-\nu-M+\sg\pi_s+P(\tau)-2.
\]
Substitute \(s-h=y\) from \eqref{eq:sdata} and use the lower bound
on \(d_1(f)\) just proved. Since \(P(\tau)\ge1-\sg\),
\[
 \tau-Y-h-Q\ge G(s)+\ell+L-a+\sg\pi_s+P(\tau)-2+d_1(f)
 \ge 2+\epsilon_s+C-a\ge2.
\]

\lead{Counting rows}
Use coordinates \(u=q_2\) and \(V=(q_2-q_1)/2\).
They determine a vertex, with
\(q_3=2V+\sg e\) and \(q_4=2V-u\).
Call a level \(u\) primary if \(u\bmod 2=p\), secondary otherwise.
By the coordinate moves of Section~\ref{sec:wedge}, the three steps
\((\Delta u,\Delta V)\) from a primary level are
\[
                         (1,0),\qquad(1,1),\qquad(-1,0).
\]
From a secondary level they are the negatives of these.
A primary level and the next secondary level thus form a zigzag row.

Consider whole rows in \(c_2(f)<u\le c_2(m)\). Every level here
is attained by \(c_2\) exactly once, at \(u+h\), as \(2\) advances
throughout \([f,m]\). An assignment to \(2\) at that level can
occur only then. Of the \(m-f\) levels, at most \(\epsilon_f\) at the
start and \(\epsilon_m\) at the end are unmatched. Discarding rows
containing a guard assigned to \(2\), the remaining count \(J_0\) satisfies
\[
 \begin{aligned}
  2J_0&\ge m-f-\epsilon_f-\epsilon_m-d_2(m)+d_2(f)\\
      &\ge R-(f-b)-\epsilon_b-\epsilon_f>Q.
 \end{aligned}
\]
Use \(d_2(f)\ge d_2(b)=b-h-p+1-\epsilon_b\), \eqref{eq:R}
and \eqref{eq:choices}. So one remaining row avoids \(\mathcal U\) too.
Let \(u_0\) be its primary level and set
\[
       t=u_0+h,\qquad k=|\mathcal U|+1,\qquad
       f<t<m,\qquad Y+h+2k\le\tau.
\]
The last inequality follows from \eqref{eq:choices}.

\subsection{Why the extra fire cannot be stopped}
Start at the \(n_2(t)\) fires on level \(u_0\) at time \(t\).
From the one with smallest \(V\), repeat \((1,0),(-1,-1)\) exactly
\(k\) times. Each step lowers both \(q_3,q_4\) by one. The first
guard on this walk, if any, would be first threatened no earlier
than \(t\), since \(c_2\) first reaches \(u_0\) then, and no later
than \(t+2k\le\tau\). Thus it cannot be assigned to \(3,4\) by
the strict decreases, or to \(0,5\) by \eqref{eq:aperture} and the
observation following it. The row has no guard assigned to \(2\).
Since the first threat lies in \((f,\tau]\), any remaining guard
would belong to \(\mathcal U\), which the row also avoids.
Hence we have \(n_2(t)+k\) distinct fires at level \(u_0\) by \(t+2k\).

Propagate this enlarged set by all \(u\)-increasing steps, deleting
guards. Every reached vertex at level \(u\) burns by \(u+h+2k\).
Every deleted guard there is first threatened between \(u+h\) and
\(u+h+2k\), since \(c_2\) advances at most once per round.
The set must be empty by level \(Y\), since no vertex there burns
through \(\tau\). Let \(y'\le Y\) be its \emph{first} empty level.
Summing the forward target bound from Section~\ref{sec:fronts} over
nonempty parent levels gives at least
\begin{equation}\label{eq:children}
             n_2(t)+k+H_2(y')-H_2(u_0)
\end{equation}
distinct deleted guards.

\lead{Assigning the deleted guards}
Assignments to \(0,5\) are again impossible. At the starting level,
\(q_4<c_4(t)\) by Lemma~\ref{lem:sharing} for the earliest fires and
by the strict decrease for the extra ones. Along forward paths
\(q_4\) rises by at most one above its initial value, because every
step from a secondary level lowers it. A claim for \(4\) after \(t\)
would require \(q_4>c_4(t)\).

We show that every deleted guard assigned to \(3\) is a joint claim
from an active parent in the run of \(2\) containing \(t\).
For \(u_0<u\le c_2(m)\), fires at \(u\) at the earliest time \(u+h\)
must come from \(u-1\) at \(u+h-1\), since \(c_2(u+h-1)=u-1\).
Conversely, each forward child of such an earliest parent is either
an earliest fire or a claim for \(2\) at \(u+h\).
The minimum \(V\) among earliest fires cannot decrease. At each
level all other propagated sites have strictly smaller \(V\) than
this minimum. Indeed this holds initially, and \(V\) increases by at
most one per step. A surviving target attaining the previous minimum
is itself an earliest fire, since \((1,0)\) is always allowed.
A child of a site below the minimum has \(q_3\le c_3(u+h)-1\),
since the parent is at least two below an earliest fire in \(q_3\).
This bound depends only on position. Even if another path threatens
the child first, that threat cannot precede \(u+h\), and \(c_3\) never
decreases. Thus the child cannot be assigned to \(3\).

Beyond \(c_2(m)\), all propagated targets satisfy
\[
           q_3\le c_3(m)+u-c_2(m)=c_3(u+h).
\]
Indeed this bound holds at level \(c_2(m)\) by the preceding argument,
and \(3\) advances continuously through \(u+h\le Y+h\le\tau-2k\).
An assignment to \(3\)
therefore requires threat exactly at \(u+h\). In that event
\(c_2(u+h)=u\), forcing uninterrupted advance of \(2\) into that
level. Every incoming parent has \(q_2=u-1=c_2(u+h-1)\) at
time \(u+h-1\), even if \(u+h\) is the first inactive round. So the guard
is a claim for \(2\) as well. This proves the assertion.

By Lemma~\ref{lem:ledger} at most \(E_2(t)\) such claims can be
assigned to \(3\). Also at most \(H_2(y')-D_2(t)\) deleted guards can
be assigned to \(2\), by the cap at the last such assignment.
All others belong to \(\mathcal U\). Comparing with \eqref{eq:children},
\[
 n_2(t)+k+H_2(y')-H_2(u_0)
       \le E_2(t)+H_2(y')-D_2(t)+|\mathcal U|.
\]
But \(n_2(t)-E_2(t)\ge H_2(u_0)-D_2(t)\), so \(k\le|\mathcal U|\).
We chose \(k=|\mathcal U|+1\). This contradiction proves
Proposition~\ref{prop:g} and hence Theorem~\ref{thm:main}. The induction
for \eqref{eq:opp} now applies at every round.\hfill\(\square\)

\section{The critical protection rate}\label{sec:rate}
Deutch, Feldheim and Hod~\cite[Section~1]{dfh} measure resources by the
\emph{cumulative} number of vertices protected through each round \(t\).
A rate \(C\) is critical if \(Ct\) fails for some finite initial fire, while
\((C+\delta)t\) suffices for every finite initial fire for each \(\delta>0\).
For the honeycomb, called the cubic triangular lattice there, they list
\(1/2\le C\le1\) as unpublished. We give a construction for the upper bound.

\begin{corollary}\label{cor:rate}
The critical protection rate of the honeycomb is exactly \(1\). A budget
of at most \(t\) protections through every round \(t\) fails even for one
initial fire. Any nonnegative cumulative allowance \(F(t)\) with
\(F(t)-t\to+\infty\) suffices for every finite initial fire. This
includes \(F(t)=(1+\delta)t\) for every \(\delta>0\).
\end{corollary}
\begin{proof}
Under the cumulative cap \(t\), list the guards in order of placement,
breaking ties arbitrarily. Guard \(j\) is placed in round \(r_j\ge j\).
Move its placement to round \(j\). Inductively the burning sets are unchanged.
All guards originally due are in place, and no guard placed early could
have burned before its original legal placement. Theorem~\ref{thm:main}
therefore gives the lower bound.

For the upper bound, put the initial fire inside a distance-\(D\) ball
about \(o\), with \(D\) a nonnegative integer. Put \((v_1,v_2,v_3,v_4,v_5)=(-x,z,-y,x,-z)\).
Choose strictly increasing positive integers \(h_1,\ldots,h_5\) with
\(h_1>D+1\), each large enough in turn that
\begin{equation}\label{eq:choose}
 F(t)-t\ \ge\ D+2+\sum_{i=1}^{j-1} h_i
 \qquad\text{for every }t\ge 2h_j-1-D .
\end{equation}
The set cut out by \(v_i<h_i\) for all five indices contains the
initial fire and is finite, since \(x,z\) are bounded on both sides.
Protect every outside neighbor of this set. Such a vertex lies on
one wall \(v_i=h_i\), with the other inequalities still strict, because
one coordinate changes per step. Give a guard of distance \(d\) from
\(o\) deadline \(d-D>0\). This is no later than its earliest possible
ignition even in the absence of guards.

For the budget, use integer allowances, taking the floor of \(F(t)\) if
necessary. This preserves the surplus condition. Put
\(k=\lceil(t+D)/2\rceil\) and write \((a,b,c,d,g)=(h_1,h_2,h_3,h_4,h_5)\).
Every guard due by \(t\) has \(|x|,|y|,|z|\le k\) by the distance
formula and \(x+y+z\in\{0,1\}\). Give each guard the integer index \(n\)
in the following table.
\begin{center}
\small
\begin{tabular}{@{}clcll@{}}
\toprule
\(i\)&Wall&\(e\)&Index \(n\)&Range of \(n\)\\
\midrule
1&\(-x=a\)&0&\(-y\)&\(n<b-a\)\\
2&\(z=b\)&1&\(b+x=1-y\)&\(b-a<n\le c\)\\
3&\(-y=c\)&0&\(b+c-z=b+x\)&\(c<n<b+d\)\\
4&\(x=d\)&1&\(b+c+d+y=b+c+1-z\)&\(b+d<n\le b+c+g\)\\
5&\(-z=g\)&0&\(b+c+d+g-x=b+c+d+y\)&\(b+c+g<n\)\\
\bottomrule
\end{tabular}
\end{center}
The last step sets \(e=0\) on a negative wall and \(e=1\) on a positive
wall. The four remaining strict inequalities give the indicated ranges.
They are disjoint, and on each wall the index determines a second
coordinate. The coordinate sum determines the third. Thus different
guards have different indices.

For every guard due by \(t\), \(n\ge-k\). On wall 1, \(n\le k\).
On walls \(i\ge2\), the table gives
\(n\le k+1+\sum_{j=2}^{i-1} h_j\).
Since \(a\ge1\), on every wall
\[
  0\le k+n\le 2k+\sum_{j=1}^{i-1}h_j
  \le t+D+1+\sum_{j=1}^{i-1}h_j < F(t).
\]
The last inequality follows from \eqref{eq:choose} because \(h_i\le k\)
implies \(t\ge2h_i-1-D\). So all guards due by round \(t\) fit in the
allowance. Protecting them at their deadlines keeps the fire inside
the finite region.
\end{proof}

\clearpage
\section*{Worked example\quad Where the nine guards go}
The final count in Section~\ref{sec:geometry} can be exact even when a
direction stops and restarts. The firefighter places nineteen
guards in all. Nine are needed to block the particular spread drawn below.
The other directions keep the fire going.

Use the original order of directions, with \(u=q_2\), \(V=-x\).
The coordinates \((u,V)\) mean
\((-V,V+(u\bmod2)-\lceil u/2\rceil,\lceil u/2\rceil)\) on the grid.
Protect the following sites one per round in increasing order of first
threat, breaking ties by increasing \(V\), then \(u\). When assigning guards
at the cap, accept smaller \(V\) first.

\begin{center}
\begin{tabular}{@{}cllc@{}}
\toprule
\(u\)&\(V\) &First threat&Guards\\
\midrule
\(4\)&\(0,1,2\)&\(4\)&3\\
\(6+2V\)&\(-3,-2,-1\)&\(6\)&3\\
\(12\)&\(3,4,\ldots,11\)&\(\max(14,2V)\)&9\\
\(14\)&\(2,3\)&\(18\)&2\\
\(16\)&\(1,2\)&\(22\)&2\\
\bottomrule
\end{tabular}
\end{center}

At round \(9\) level \(u=7\) has two earliest fires at \(V=3,4\).
The orange arrows add \(V=2\) and then \(V=1\).
Teal edges show the forward spread from all four sites. The last site at \(u=15\) has
two forward neighbors, both guarded by round 22. The first empty level is 16.

\begin{center}
\begin{tikzpicture}[scale=.84,line cap=round,line join=round,font=\sffamily\small]

\draw[muted!24,line width=.65pt] (-5.1962,0.000)--(-6.0622,0.500);
\draw[muted!24,line width=.65pt] (-5.1962,0.000)--(-4.3301,0.500);
\fill[muted!35] (-5.1962,0.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-3.4641,0.000)--(-4.3301,0.500);
\draw[muted!24,line width=.65pt] (-3.4641,0.000)--(-2.5981,0.500);
\fill[muted!35] (-3.4641,0.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-1.7321,0.000)--(-2.5981,0.500);
\draw[muted!24,line width=.65pt] (-1.7321,0.000)--(-0.8660,0.500);
\fill[muted!35] (-1.7321,0.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (0.0000,0.000)--(-0.8660,0.500);
\draw[muted!24,line width=.65pt] (0.0000,0.000)--(0.8660,0.500);
\fill[muted!35] (0.0000,0.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (1.7321,0.000)--(0.8660,0.500);
\draw[muted!24,line width=.65pt] (1.7321,0.000)--(2.5981,0.500);
\fill[muted!35] (1.7321,0.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (3.4641,0.000)--(2.5981,0.500);
\draw[muted!24,line width=.65pt] (3.4641,0.000)--(4.3301,0.500);
\fill[muted!35] (3.4641,0.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (5.1962,0.000)--(4.3301,0.500);
\draw[muted!24,line width=.65pt] (5.1962,0.000)--(6.0622,0.500);
\fill[muted!35] (5.1962,0.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (6.9282,0.000)--(6.0622,0.500);
\draw[muted!24,line width=.65pt] (6.9282,0.000)--(7.7942,0.500);
\fill[muted!35] (6.9282,0.000) circle (1.45pt);
\fill[muted!35] (-6.0622,0.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-4.3301,0.500)--(-5.1962,1.500);
\fill[muted!35] (-4.3301,0.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-2.5981,0.500)--(-3.4641,1.500);
\fill[muted!35] (-2.5981,0.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-0.8660,0.500)--(-1.7321,1.500);
\fill[muted!35] (-0.8660,0.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (0.8660,0.500)--(0.0000,1.500);
\fill[muted!35] (0.8660,0.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (2.5981,0.500)--(1.7321,1.500);
\fill[muted!35] (2.5981,0.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (4.3301,0.500)--(3.4641,1.500);
\fill[muted!35] (4.3301,0.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (6.0622,0.500)--(5.1962,1.500);
\fill[muted!35] (6.0622,0.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (7.7942,0.500)--(6.9282,1.500);
\fill[muted!35] (7.7942,0.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-5.1962,1.500)--(-6.0622,2.000);
\draw[muted!24,line width=.65pt] (-5.1962,1.500)--(-4.3301,2.000);
\fill[muted!35] (-5.1962,1.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-3.4641,1.500)--(-4.3301,2.000);
\draw[muted!24,line width=.65pt] (-3.4641,1.500)--(-2.5981,2.000);
\fill[muted!35] (-3.4641,1.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-1.7321,1.500)--(-2.5981,2.000);
\draw[muted!24,line width=.65pt] (-1.7321,1.500)--(-0.8660,2.000);
\fill[muted!35] (-1.7321,1.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (0.0000,1.500)--(-0.8660,2.000);
\draw[muted!24,line width=.65pt] (0.0000,1.500)--(0.8660,2.000);
\fill[muted!35] (0.0000,1.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (1.7321,1.500)--(0.8660,2.000);
\draw[muted!24,line width=.65pt] (1.7321,1.500)--(2.5981,2.000);
\fill[muted!35] (1.7321,1.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (3.4641,1.500)--(2.5981,2.000);
\draw[muted!24,line width=.65pt] (3.4641,1.500)--(4.3301,2.000);
\fill[muted!35] (3.4641,1.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (5.1962,1.500)--(4.3301,2.000);
\draw[muted!24,line width=.65pt] (5.1962,1.500)--(6.0622,2.000);
\fill[muted!35] (5.1962,1.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (6.9282,1.500)--(6.0622,2.000);
\draw[muted!24,line width=.65pt] (6.9282,1.500)--(7.7942,2.000);
\fill[muted!35] (6.9282,1.500) circle (1.45pt);
\fill[muted!35] (-6.0622,2.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-4.3301,2.000)--(-5.1962,3.000);
\fill[muted!35] (-4.3301,2.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-2.5981,2.000)--(-3.4641,3.000);
\fill[muted!35] (-2.5981,2.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-0.8660,2.000)--(-1.7321,3.000);
\fill[muted!35] (-0.8660,2.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (0.8660,2.000)--(0.0000,3.000);
\fill[muted!35] (0.8660,2.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (2.5981,2.000)--(1.7321,3.000);
\fill[muted!35] (2.5981,2.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (4.3301,2.000)--(3.4641,3.000);
\fill[muted!35] (4.3301,2.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (6.0622,2.000)--(5.1962,3.000);
\fill[muted!35] (6.0622,2.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (7.7942,2.000)--(6.9282,3.000);
\fill[muted!35] (7.7942,2.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-5.1962,3.000)--(-6.0622,3.500);
\draw[muted!24,line width=.65pt] (-5.1962,3.000)--(-4.3301,3.500);
\fill[muted!35] (-5.1962,3.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-3.4641,3.000)--(-4.3301,3.500);
\draw[muted!24,line width=.65pt] (-3.4641,3.000)--(-2.5981,3.500);
\fill[muted!35] (-3.4641,3.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-1.7321,3.000)--(-2.5981,3.500);
\draw[muted!24,line width=.65pt] (-1.7321,3.000)--(-0.8660,3.500);
\fill[muted!35] (-1.7321,3.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (0.0000,3.000)--(-0.8660,3.500);
\draw[muted!24,line width=.65pt] (0.0000,3.000)--(0.8660,3.500);
\fill[muted!35] (0.0000,3.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (1.7321,3.000)--(0.8660,3.500);
\draw[muted!24,line width=.65pt] (1.7321,3.000)--(2.5981,3.500);
\fill[muted!35] (1.7321,3.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (3.4641,3.000)--(2.5981,3.500);
\draw[muted!24,line width=.65pt] (3.4641,3.000)--(4.3301,3.500);
\fill[muted!35] (3.4641,3.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (5.1962,3.000)--(4.3301,3.500);
\draw[muted!24,line width=.65pt] (5.1962,3.000)--(6.0622,3.500);
\fill[muted!35] (5.1962,3.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (6.9282,3.000)--(6.0622,3.500);
\draw[muted!24,line width=.65pt] (6.9282,3.000)--(7.7942,3.500);
\fill[muted!35] (6.9282,3.000) circle (1.45pt);
\fill[muted!35] (-6.0622,3.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-4.3301,3.500)--(-5.1962,4.500);
\fill[muted!35] (-4.3301,3.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-2.5981,3.500)--(-3.4641,4.500);
\fill[muted!35] (-2.5981,3.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-0.8660,3.500)--(-1.7321,4.500);
\fill[muted!35] (-0.8660,3.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (0.8660,3.500)--(0.0000,4.500);
\fill[muted!35] (0.8660,3.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (2.5981,3.500)--(1.7321,4.500);
\fill[muted!35] (2.5981,3.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (4.3301,3.500)--(3.4641,4.500);
\fill[muted!35] (4.3301,3.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (6.0622,3.500)--(5.1962,4.500);
\fill[muted!35] (6.0622,3.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (7.7942,3.500)--(6.9282,4.500);
\fill[muted!35] (7.7942,3.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-5.1962,4.500)--(-6.0622,5.000);
\draw[muted!24,line width=.65pt] (-5.1962,4.500)--(-4.3301,5.000);
\fill[muted!35] (-5.1962,4.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-3.4641,4.500)--(-4.3301,5.000);
\draw[muted!24,line width=.65pt] (-3.4641,4.500)--(-2.5981,5.000);
\fill[muted!35] (-3.4641,4.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-1.7321,4.500)--(-2.5981,5.000);
\draw[muted!24,line width=.65pt] (-1.7321,4.500)--(-0.8660,5.000);
\fill[muted!35] (-1.7321,4.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (0.0000,4.500)--(-0.8660,5.000);
\draw[muted!24,line width=.65pt] (0.0000,4.500)--(0.8660,5.000);
\fill[muted!35] (0.0000,4.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (1.7321,4.500)--(0.8660,5.000);
\draw[muted!24,line width=.65pt] (1.7321,4.500)--(2.5981,5.000);
\fill[muted!35] (1.7321,4.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (3.4641,4.500)--(2.5981,5.000);
\draw[muted!24,line width=.65pt] (3.4641,4.500)--(4.3301,5.000);
\fill[muted!35] (3.4641,4.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (5.1962,4.500)--(4.3301,5.000);
\draw[muted!24,line width=.65pt] (5.1962,4.500)--(6.0622,5.000);
\fill[muted!35] (5.1962,4.500) circle (1.45pt);
\draw[muted!24,line width=.65pt] (6.9282,4.500)--(6.0622,5.000);
\draw[muted!24,line width=.65pt] (6.9282,4.500)--(7.7942,5.000);
\fill[muted!35] (6.9282,4.500) circle (1.45pt);
\fill[muted!35] (-6.0622,5.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-4.3301,5.000)--(-5.1962,6.000);
\fill[muted!35] (-4.3301,5.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-2.5981,5.000)--(-3.4641,6.000);
\fill[muted!35] (-2.5981,5.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-0.8660,5.000)--(-1.7321,6.000);
\fill[muted!35] (-0.8660,5.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (0.8660,5.000)--(0.0000,6.000);
\fill[muted!35] (0.8660,5.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (2.5981,5.000)--(1.7321,6.000);
\fill[muted!35] (2.5981,5.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (4.3301,5.000)--(3.4641,6.000);
\fill[muted!35] (4.3301,5.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (6.0622,5.000)--(5.1962,6.000);
\fill[muted!35] (6.0622,5.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (7.7942,5.000)--(6.9282,6.000);
\fill[muted!35] (7.7942,5.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-5.1962,6.000)--(-6.0622,6.500);
\draw[muted!24,line width=.65pt] (-5.1962,6.000)--(-4.3301,6.500);
\fill[muted!35] (-5.1962,6.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-3.4641,6.000)--(-4.3301,6.500);
\draw[muted!24,line width=.65pt] (-3.4641,6.000)--(-2.5981,6.500);
\fill[muted!35] (-3.4641,6.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (-1.7321,6.000)--(-2.5981,6.500);
\draw[muted!24,line width=.65pt] (-1.7321,6.000)--(-0.8660,6.500);
\fill[muted!35] (-1.7321,6.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (0.0000,6.000)--(-0.8660,6.500);
\draw[muted!24,line width=.65pt] (0.0000,6.000)--(0.8660,6.500);
\fill[muted!35] (0.0000,6.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (1.7321,6.000)--(0.8660,6.500);
\draw[muted!24,line width=.65pt] (1.7321,6.000)--(2.5981,6.500);
\fill[muted!35] (1.7321,6.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (3.4641,6.000)--(2.5981,6.500);
\draw[muted!24,line width=.65pt] (3.4641,6.000)--(4.3301,6.500);
\fill[muted!35] (3.4641,6.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (5.1962,6.000)--(4.3301,6.500);
\draw[muted!24,line width=.65pt] (5.1962,6.000)--(6.0622,6.500);
\fill[muted!35] (5.1962,6.000) circle (1.45pt);
\draw[muted!24,line width=.65pt] (6.9282,6.000)--(6.0622,6.500);
\draw[muted!24,line width=.65pt] (6.9282,6.000)--(7.7942,6.500);
\fill[muted!35] (6.9282,6.000) circle (1.45pt);
\fill[muted!35] (-6.0622,6.500) circle (1.45pt);
\fill[muted!35] (-4.3301,6.500) circle (1.45pt);
\fill[muted!35] (-2.5981,6.500) circle (1.45pt);
\fill[muted!35] (-0.8660,6.500) circle (1.45pt);
\fill[muted!35] (0.8660,6.500) circle (1.45pt);
\fill[muted!35] (2.5981,6.500) circle (1.45pt);
\fill[muted!35] (4.3301,6.500) circle (1.45pt);
\fill[muted!35] (6.0622,6.500) circle (1.45pt);
\fill[muted!35] (7.7942,6.500) circle (1.45pt);
\draw[deep!80,line width=1.05pt] (1.7321,0.000)--(0.8660,0.500);
\draw[deep!80,line width=1.05pt] (1.7321,0.000)--(2.5981,0.500);
\draw[deep!80,line width=1.05pt] (3.4641,0.000)--(2.5981,0.500);
\draw[deep!80,line width=1.05pt] (3.4641,0.000)--(4.3301,0.500);
\draw[deep!80,line width=1.05pt] (5.1962,0.000)--(4.3301,0.500);
\draw[deep!80,line width=1.05pt] (5.1962,0.000)--(6.0622,0.500);
\draw[deep!80,line width=1.05pt] (6.9282,0.000)--(6.0622,0.500);
\draw[deep!80,line width=1.05pt] (6.9282,0.000)--(7.7942,0.500);
\draw[deep!80,line width=1.05pt] (0.8660,0.500)--(0.0000,1.500);
\draw[deep!80,line width=1.05pt] (2.5981,0.500)--(1.7321,1.500);
\draw[deep!80,line width=1.05pt] (4.3301,0.500)--(3.4641,1.500);
\draw[deep!80,line width=1.05pt] (6.0622,0.500)--(5.1962,1.500);
\draw[deep!80,line width=1.05pt] (7.7942,0.500)--(6.9282,1.500);
\draw[deep!80,line width=1.05pt] (0.0000,1.500)--(-0.8660,2.000);
\draw[deep!80,line width=1.05pt] (0.0000,1.500)--(0.8660,2.000);
\draw[deep!80,line width=1.05pt] (1.7321,1.500)--(0.8660,2.000);
\draw[deep!80,line width=1.05pt] (1.7321,1.500)--(2.5981,2.000);
\draw[deep!80,line width=1.05pt] (3.4641,1.500)--(2.5981,2.000);
\draw[deep!80,line width=1.05pt] (3.4641,1.500)--(4.3301,2.000);
\draw[deep!80,line width=1.05pt] (5.1962,1.500)--(4.3301,2.000);
\draw[deep!80,line width=1.05pt] (5.1962,1.500)--(6.0622,2.000);
\draw[deep!80,line width=1.05pt] (6.9282,1.500)--(6.0622,2.000);
\draw[deep!80,line width=1.05pt] (6.9282,1.500)--(7.7942,2.000);
\draw[deep!80,line width=1.05pt] (-0.8660,2.000)--(-1.7321,3.000);
\draw[deep!80,line width=1.05pt] (0.8660,2.000)--(0.0000,3.000);
\draw[deep!80,line width=1.05pt] (2.5981,2.000)--(1.7321,3.000);
\draw[deep!80,line width=1.05pt] (4.3301,2.000)--(3.4641,3.000);
\draw[deep!80,line width=1.05pt] (6.0622,2.000)--(5.1962,3.000);
\draw[deep!80,line width=1.05pt] (7.7942,2.000)--(6.9282,3.000);
\draw[deep!80,line width=1.05pt] (-1.7321,3.000)--(-2.5981,3.500);
\draw[deep!80,line width=1.05pt] (-1.7321,3.000)--(-0.8660,3.500);
\draw[deep!80,line width=1.05pt] (0.0000,3.000)--(-0.8660,3.500);
\draw[deep!80,line width=1.05pt] (0.0000,3.000)--(0.8660,3.500);
\draw[deep!80,line width=1.05pt] (1.7321,3.000)--(0.8660,3.500);
\draw[deep!80,line width=1.05pt] (1.7321,3.000)--(2.5981,3.500);
\draw[deep!80,line width=1.05pt] (3.4641,3.000)--(2.5981,3.500);
\draw[deep!80,line width=1.05pt] (3.4641,3.000)--(4.3301,3.500);
\draw[deep!80,line width=1.05pt] (5.1962,3.000)--(4.3301,3.500);
\draw[deep!80,line width=1.05pt] (5.1962,3.000)--(6.0622,3.500);
\draw[deep!80,line width=1.05pt] (6.9282,3.000)--(6.0622,3.500);
\draw[deep!80,line width=1.05pt] (6.9282,3.000)--(7.7942,3.500);
\draw[deep!80,line width=1.05pt] (-2.5981,3.500)--(-3.4641,4.500);
\draw[deep!80,line width=1.05pt] (-0.8660,3.500)--(-1.7321,4.500);
\draw[deep!80,line width=1.05pt] (-3.4641,4.500)--(-4.3301,5.000);
\draw[deep!80,line width=1.05pt] (-3.4641,4.500)--(-2.5981,5.000);
\draw[deep!80,line width=1.05pt] (-1.7321,4.500)--(-2.5981,5.000);
\draw[deep!80,line width=1.05pt] (-1.7321,4.500)--(-0.8660,5.000);
\draw[deep!80,line width=1.05pt] (-4.3301,5.000)--(-5.1962,6.000);
\draw[deep!80,line width=1.05pt] (-5.1962,6.000)--(-6.0622,6.500);
\draw[deep!80,line width=1.05pt] (-5.1962,6.000)--(-4.3301,6.500);
\draw[-{Stealth[length=4pt,width=4pt]},burn,shorten <=2pt,shorten >=3pt,line width=1.65pt] (5.1962,0.000)--(4.3301,0.500);
\draw[-{Stealth[length=4pt,width=4pt]},burn,shorten <=2pt,shorten >=3pt,line width=1.65pt] (4.3301,0.500)--(3.4641,0.000);
\draw[-{Stealth[length=4pt,width=4pt]},burn,shorten <=2pt,shorten >=3pt,line width=1.65pt] (3.4641,0.000)--(2.5981,0.500);
\draw[-{Stealth[length=4pt,width=4pt]},burn,shorten <=2pt,shorten >=3pt,line width=1.65pt] (2.5981,0.500)--(1.7321,0.000);
\filldraw[fill=deep,draw=white,line width=.45pt] (1.7321,0.000) circle (4.15pt);
\node[below=3pt,text=ink] at (1.7321,0.000) {$1$};
\filldraw[fill=deep,draw=white,line width=.45pt] (3.4641,0.000) circle (4.15pt);
\node[below=3pt,text=ink] at (3.4641,0.000) {$2$};
\filldraw[fill=burn,draw=white,line width=.45pt] (5.1962,0.000) circle (4.15pt);
\node[below=3pt,text=ink] at (5.1962,0.000) {$3$};
\filldraw[fill=burn,draw=white,line width=.45pt] (6.9282,0.000) circle (4.15pt);
\node[below=3pt,text=ink] at (6.9282,0.000) {$4$};
\filldraw[fill=deep!82,draw=white,line width=.45pt] (0.8660,0.500) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (2.5981,0.500) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (4.3301,0.500) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (6.0622,0.500) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (7.7942,0.500) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (0.0000,1.500) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (1.7321,1.500) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (3.4641,1.500) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (5.1962,1.500) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (6.9282,1.500) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (-0.8660,2.000) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (0.8660,2.000) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (2.5981,2.000) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (4.3301,2.000) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (6.0622,2.000) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (7.7942,2.000) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (-1.7321,3.000) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (0.0000,3.000) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (1.7321,3.000) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (3.4641,3.000) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (5.1962,3.000) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (6.9282,3.000) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (-2.5981,3.500) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (-0.8660,3.500) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (-3.4641,4.500) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (-1.7321,4.500) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (-4.3301,5.000) circle (2.8pt);
\filldraw[fill=deep!82,draw=white,line width=.45pt] (-5.1962,6.000) circle (2.8pt);
\node[draw=ink,line width=1.05pt,fill=ink!6,inner sep=0pt,minimum size=14pt,rounded corners=1.2pt,text=ink,font=\sffamily\bfseries\small] at (0.8660,3.500) {2};
\node[draw=ink,line width=1.05pt,fill=ink!6,inner sep=0pt,minimum size=14pt,rounded corners=1.2pt,text=ink,font=\sffamily\bfseries\small] at (2.5981,3.500) {2};
\node[draw=ink,line width=1.05pt,fill=ink!6,inner sep=0pt,minimum size=14pt,rounded corners=1.2pt,text=ink,font=\sffamily\bfseries\small] at (4.3301,3.500) {2};
\node[draw=ink,line width=1.05pt,fill=ink!6,inner sep=0pt,minimum size=14pt,rounded corners=1.2pt,text=ink,font=\sffamily\bfseries\small] at (6.0622,3.500) {2};
\node[draw=ink,line width=1.05pt,fill=ink!6,inner sep=0pt,minimum size=14pt,rounded corners=1.2pt,text=ink,font=\sffamily\bfseries\small] at (7.7942,3.500) {3};
\node[draw=ink,line width=1.05pt,fill=ink!6,inner sep=0pt,minimum size=14pt,rounded corners=1.2pt,text=ink,font=\sffamily\bfseries\small] at (-2.5981,5.000) {2};
\node[draw=burn,line width=1.05pt,fill=burn!6,inner sep=0pt,minimum size=14pt,rounded corners=1.2pt,text=burn,font=\sffamily\bfseries\small] at (-0.8660,5.000) {$\ast$};
\node[draw=ink,line width=1.05pt,fill=ink!6,inner sep=0pt,minimum size=14pt,rounded corners=1.2pt,text=ink,font=\sffamily\bfseries\small] at (-6.0622,6.500) {2};
\node[draw=burn,line width=1.05pt,fill=burn!6,inner sep=0pt,minimum size=14pt,rounded corners=1.2pt,text=burn,font=\sffamily\bfseries\small] at (-4.3301,6.500) {$\ast$};
\node[anchor=east,text=muted] at (-6.82,0.0) {$u=7$};
\node[anchor=east,text=muted] at (-6.82,1.5) {$u=9$};
\node[anchor=east,text=muted] at (-6.82,3.0) {$u=11$};
\node[anchor=east,text=muted] at (-6.82,4.5) {$u=13$};
\node[anchor=east,text=muted] at (-6.82,6.0) {$u=15$};
\node[text=muted,anchor=north] at (0.65,-.10) {\(V\)};
\node[anchor=west,align=left,font=\sffamily\small,text=ink,fill=white,inner sep=5pt] at (1.3,5.98) {\textbf{Squares show assignments}\\[3pt]
\(2\)\quad Six guards assigned to direction 2\\
\(3\)\quad One joint claim assigned to 3\\
\textcolor{burn}{\(\ast\)}\quad Two unassigned guards};
\end{tikzpicture}
\end{center}

\noindent The four starting sites gain five more targets in total, one on
each arrival at an even level from 8 to 16. Thus \(2+2+5=9\) guards
are needed. The cap for direction \(2\) allows only
\(H_2(16)-D_2(9)=8-2=6\) new assignments. Its one credit at round 9
allows one transfer. That leaves exactly two extra guards to pay for
the two extra starting sites.

\medskip
\noindent\cmt{Reproducing the example.} Run \texttt{python3 Honeycomb\_Audit.py}
with Python 3.9 or later. It replays all 22 rounds from the adjacency
rule and checks the local inequalities in the proof by cancellation
of integer coefficients. The worked example is separate from the Lean proof.

\medskip
\begingroup\raggedright\noindent\cmt{Formal verification.} The project \texttt{Honeycomb\_v1.0.zip}
uses Lean 4.33.0. \texttt{Honeycomb.sharp} proves Theorem~1 and
Corollary~2 for every positive round. \texttt{BrickOptimal.lean} gives the bounds
from any starting vertex. In \texttt{Critical.lean}, \texttt{Honeycomb.Rate.critical\_one}
proves both budget statements of Corollary~7 for integer allowances.
\par\endgroup\end{document}